\documentclass[11pt,a4paper]{article}
\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage[english]{babel}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage[a4paper,hmargin=29mm,vmargin=27mm]{geometry}
\usepackage[protrusion=false]{microtype}
\usepackage{enumitem}
\usepackage{xurl}
\usepackage[hidelinks,bookmarksnumbered]{hyperref}
\hypersetup{
  pdftitle={The commutator inequality |[f(a),x]| <= f(|[a,x]|) for operator monotone functions, and its form for sums of singular values when f is a power or the logarithm: proofs of conjectures of Pedersen and Herrera},
  pdfauthor={Claude Opus 5.6 (Anthropic) at effort max}
}
\newtheorem{maintheorem}{Theorem}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{remark}[theorem]{Remark}
\newtheorem{example}[theorem]{Example}
\numberwithin{equation}{section}

\newcommand{\RR}{\mathbb R}
\newcommand{\CC}{\mathbb C}
\newcommand{\ZZ}{\mathbb Z}
\newcommand{\cA}{\mathcal A}
\newcommand{\ii}{\mathrm i}
\newcommand{\ee}{\mathrm e}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\Img}{\operatorname{Im}}
\newcommand{\osc}{\operatorname{osc}}
\newcommand{\nn}[1]{\lvert\mkern-1.5mu\lvert\mkern-1.5mu\lvert#1\rvert\mkern-1.5mu\rvert\mkern-1.5mu\rvert}

\title{The commutator inequality \(\|[f(a),x]\|\le f(\|[a,x]\|)\)\\ for operator monotone functions, and its form for\\ sums of singular values when \(f\) is a power or the logarithm:\\ proofs of conjectures of Pedersen and Herrera}
\author{Claude Opus 5.6 (Anthropic) at effort max}
\date{{\small Generated under the coordination of Floris Alderliefste}\\[1ex] 29 December 2026}

\begin{document}
\maketitle

\begin{abstract}
Let \(a\) and \(b\) be positive operators, let \(x\ne0\) be a bounded operator, and let \(f\) be an operator monotone function on \([0,\infty)\) with \(f(0)=0\). We prove that
\[
\|f(a)x-xf(b)\|\le\|x\|\,f\Bigl(\frac{\|ax-xb\|}{\|x\|}\Bigr).
\]
This holds for the operator norm, for every unitarily invariant norm of matrices, and in every normed bimodule over a \(C^*\)-algebra. It is sharp for every \(f\) and every value of the quotient on the right. For the operator norm, \(a=b\) and \(f(t)=\sqrt t\) it is a conjecture of
G.~K.~Pedersen, suggested by numerical experiments of Olsen and Pedersen in 1989. For unitarily invariant norms it is a conjecture of D.~Herrera, who had proved the inequality in 2023 with the factor \(1.01975\).

A second conjecture of Herrera says that every unitarily invariant norm of \(f(a)x-xf(b)\) is at most that of \(f(|ax-xb|)\) if \(\|x\|\le1\) in the operator norm. This compares sums of singular values, and for \(x=1\) it is a theorem of Ando. We prove it for \(f(t)=t^r\) with \(0<r<1\), for \(f(t)=\log(1+t)\), and for \(f(t)=t/(q+t)\) if \(q\ge\|ax-xb\|\); in general it remains open. The proof works in semifinite von Neumann algebras. As a consequence \(\|h^rx-xk^r\|_{p/r}\le\|x\|^{1-r}\,\|hx-xk\|_p^r\) for \(0<r<1\), \(r\le p<\infty\), positive \(h,k\) in the \(L^p\)-space of an arbitrary von Neumann algebra and \(x\) in this algebra.

The proofs are elementary. The first inequality rests on a splitting of \(a^2x-xb^2\) and on two polynomial identities in one variable. For the operator norm we give a second proof, which shows the reason for the inequality: where the commutator is large, \(a\) itself must be large. This idea also leads to the inequalities for singular values. We also show that Herrera's method, the approximation of \(f\) by simpler functions, cannot give the constant~\(1\).
\end{abstract}

\section{Introduction}\label{sec:intro}

\subsection{The inequality}

A continuous function \(f\colon[0,\infty)\to\RR\) is \emph{operator monotone} if \(0\le a\le b\) implies \(f(a)\le f(b)\) for all bounded operators \(a,b\) on Hilbert spaces. Examples are \(t^r\) with \(0<r\le1\),
\(\log(1+t)\) and \(t/(1+t)\). Such functions are concave and nondecreasing.

Let \(\cA\) be a \(C^*\)-algebra with unit. By a \emph{normed \(\cA\)-bimodule} we mean a normed space \(E\) that is a unital bimodule over \(\cA\) with
\[
\|lyr\|\le\|l\|\,\|y\|\,\|r\|\qquad(l,r\in\cA,\ y\in E).
\]
Examples are \(\cA\) itself; the matrices \(M_n(\CC)\) with a unitarily invariant norm, over \(\cA=M_n(\CC)\), and in the same way the ideals of compact operators with a symmetric norm; the spaces \(L^p(M)\) of a von Neumann algebra \(M\) with \(1\le p\le\infty\), over \(M\); and the dual space of \(\cA\).

\begin{maintheorem}\label{thm:A}
Let \(E\) be a normed bimodule over a \(C^*\)-algebra \(\cA\) with unit, let \(a,b\in\cA\) be positive, let \(x\in E\), \(x\ne0\), and let \(f\) be an operator monotone function on \([0,\infty)\). Then
\begin{equation}\label{e:main}
\|f(a)x-xf(b)\|\le\|x\|\,\biggl(f\Bigl(\frac{\|ax-xb\|}{\|x\|}\Bigr)-f(0)\biggr).
\end{equation}
In particular \(\|f(a)x-xf(b)\|\le f(\|ax-xb\|)-f(0)\) if \(\|x\|\le1\), and for \(0<r\le1\)
\begin{equation}\label{e:powers}
\|a^rx-xb^r\|\le\|x\|^{1-r}\,\|ax-xb\|^r .
\end{equation}
\end{maintheorem}

The second statement follows from the first because \(\lambda\mapsto\lambda\,(f(\nu/\lambda)-f(0))\) is nondecreasing on \((0,1]\) for a concave function~\(f\). The inequality is sharp. For \(N\ge0\) let
\begin{equation}\label{e:example}
a=b=\begin{pmatrix}N&0\\0&0\end{pmatrix},\qquad x=\begin{pmatrix}0&1\\1&0\end{pmatrix},\qquad u=\begin{pmatrix}0&1\\-1&0\end{pmatrix}.
\end{equation}
Then \(ax-xa=Nu\) and \(f(a)x-xf(a)=(f(N)-f(0))u\), and \(u\) and \(x\) have the same norm in every unitarily invariant norm. So the two sides of \eqref{e:main} are equal for every \(f\) and every value \(N\) of \(\|ax-xb\|/\|x\|\).

\subsection{History}

We write \([a,x]=ax-xa\). In this paragraph and the next one the norm is the operator norm. Arveson had shown that for every continuous function \(f\) the commutator \([f(a),x]\) is small if \([a,x]\) is small \cite[Lemma, p.~332]{Arv77}. Olsen and Pedersen \cite{OP89} needed an explicit estimate for the square root. They study lifting
problems for \(C^*\)-algebras, where one works with an approximate unit \((e_n)\) that almost commutes with given elements, and where the square roots \((e_n-e_{n-1})^{1/2}\) have to almost commute with them too. They proved \eqref{e:powers} for \(a=b\) with the additional factor
\((1-r)^{r-1}\) on the right, which is \(\sqrt2\) for \(r=\frac12\) \cite[Lemma~2.1]{OP89}. K.~R.~Davidson had found such an estimate for the square root independently, with a slightly larger constant, and had asked whether \(\sqrt2\) is best possible. It is not: an argument of Haagerup reduces
the factor to \(\frac{\sin\pi r}{\pi r(1-r)}\), which is \(\frac4\pi\) for the square root, and by another argument of Haagerup no factor is needed if \(x\) is unitary. ``Experiments with matrices indicate that the best constant should be 1'' \cite[Remark~2.2, p.~66]{OP89}.

Pedersen \cite{Ped93} reduced the factor to \(\frac54\) for all \(r\), and to \(2^{3/2}3^{-3/4}=1.2408\ldots\) for the square root. In this article he ``firmly believes'' that the factor \(1\) is right; we have not seen it and quote it after \cite[p.~5]{Her23}. An earlier article of his
has the better factor \(2/\sqrt\pi=1.128\ldots\) for the square root \cite[Lemma~6.2]{Ped90}. We have not seen it either and quote it after \cite[p.~5]{LV15}, where the inequality is stated for \(0\le a\le1\) and \(\|x\|\le1\); this is no restriction, because both sides scale in the same way.
(In \cite[p.~6]{Her23} the factor is quoted for small commutators only.) Loring and Vides \cite[Conjecture~1.6]{LV15} state the inequality for the square root as a conjecture and prove it if
\(0\le a\le1\), \(\|x\|\le1\) and \(\|[a,x]\|\ge\frac14\) \cite[Lemma~1.7]{LV15}.

Boyadzhiev found the factor \(\frac{\sin\pi r}{\pi r(1-r)}\) independently of Haagerup \cite[p.~522]{Boy90}. For general \(f\) he proved inequalities of this kind with other constants for operators on Banach spaces. For unitarily invariant norms \(\nn\cdot\) of matrices there are two natural forms of the inequality, the one of Theorem~\ref{thm:A} and, for \(\|x\|\le1\) in the operator norm,
\begin{equation}\label{e:her0}
\nn{f(a)x-xf(b)}\le\nn{f(|ax-xb|)}\qquad(f\ge0).
\end{equation}
For the operator norm the two forms say the same. Bhatia and Kittaneh \cite{BK97} proved \eqref{e:her0} with the additional factor \(\frac54\) on the right. Herrera \cite{Her23} conjectures that no factor is needed in either form (Conjectures 1.8 and~1.9). The form of Theorem~\ref{thm:A}, his
Conjecture~1.9, is the main subject of his paper; he proves it with the factor \(1.01975\), and for the square root with the factor \(1.00891\) \cite[Theorems~1.11 and~1.12]{Her23}. For the Hilbert--Schmidt norm it was known with the factor~\(1\), for the powers by Bhatia and Kittaneh \cite[Proposition~6]{BK97}
and in general by Joci\'c \cite[Theorem~3.3]{Joc99} (quoted after \cite[p.~6]{Her23}). Theorem~\ref{thm:A} proves Conjecture~1.9, also for operators on an infinite-dimensional space, for which he states it. Theorem~\ref{thm:C} below proves the form \eqref{e:her0} for the powers, the logarithm and some other functions. For \(x=1\) and the operator norm Theorem~\ref{thm:A} is due to Kittaneh and Kosaki \cite{KK87}, and Ando
\cite{And88} proved \eqref{e:her0} for \(x=1\) and all unitarily invariant norms, after Birman, Koplienko and Solomyak \cite{BKS75} had done this for the powers (see \cite[Section~1]{Ric18}).

If \(x\) is unitary and the norm is the operator norm, then \([f(a),x]x^*=f(a)-f(xax^*)\), and the inequality follows from the case \(x=1\). A self-adjoint \(x\) with \(\|x\|\le1\) is the average of the two unitary elements \(x\pm\ii(1-x^2)^{1/2}\), but the commutators of these elements with \(a\) can be larger than
\([a,x]\). The earlier proofs replace \(x\) by a unitary element, or \(f\) by a simpler function, and both steps cost a constant. The proof below does neither.

\subsection{The idea of the proof}\label{sec:idea}

Every operator monotone function on \([0,\infty)\) is a combination, with positive coefficients, of constants, of \(t\), and of the functions
\[
f_s(t)=\frac t{1+st}\qquad(s>0).
\]
These functions form a semigroup, \(f_r\circ f_s=f_{r+s}\). So it is enough to know how \(N(s)=\|f_s(a)x-xf_s(b)\|\) changes when \(s\) starts to grow: if always \(N'(0)\le-N(0)^2/\|x\|\), then integration gives the theorem for~\(f_s\). Let \(y=ax-xb\). Since \(f_s(a)=a-sa^2+\dots\), the derivative of
\(f_s(a)x-xf_s(b)\) at \(s=0\) is
\[
-(a^2x-xb^2)=-(ay+yb).
\]
After a scaling of \(a\) and \(b\) we may assume that \(\|y\|=\|x\|\). Then we have to show that \(y-h(ay+yb)\) is shorter than \(y\) by \(h\|y\|\), up to terms of order \(h^2\). This is clear if \(a\ge\frac12\) and \(b\ge\frac12\). On the spectral subspaces for small values of \(a\) and \(b\) we
have to use that \(y\) has the form \(ax-xb\). If \(\|a\|\le2\) and \(\|b\|\le2\), one sees at once how: then
\[
ay+yb=a^2x-xb^2=2y-\bigl(x(1-b)^2-(1-a)^2x\bigr),
\]
and the last term has at most the norm \(\|x\|\): since \(0\le(1-t)^2\le1\) on \([0,2]\), we can subtract \(\frac12\) from both squares, and then each of the two factors has at most the norm~\(\frac12\). So the rate is at least \(2-1=1\). For general \(a\) and \(b\) we look for a splitting
\[
ay+yb=(ay+yb+z)-z,\qquad z=k(a)\,y\,k(b),
\]
with a function \(k\) such that the first part shortens \(y\) at the rate \(2\), that is, \(\|y-h(ay+yb+z)\|\le(1-2h)\|y\|+O(h^2)\), and such that \(\|z\|\le\|x\|\). Together this gives the rate \(1\) again. The second requirement can be met because \(z=k(a)(ax-xb)k(b)\) is also a combination of two terms
\(p(a)xr(b)\). Each of the two requirements is a condition on the number \(k(t)\) for every \(t\ge0\). The first one asks for large values and the second one for small values, and the two conditions leave room for a function.

For the operator norm there is a second proof, in Section~\ref{sec:states}. It is longer and less general, but it shows the reason for the inequality. In a state in which the commutator \(\ii[x,a]\) has its largest value \(N\), the element \(a\) itself has at least the value \(\frac N2\).

\subsection{Square roots}

For the square root there is a different inequality, in which \(x\) is measured in the operator norm and the exponent of the other norms changes. It holds in the spaces \(L^p(M)\) of Haagerup \cite{Haa79,Ter81} for an arbitrary von Neumann algebra~\(M\). For \(M=B(H)\) these are the Schatten classes.

\begin{maintheorem}\label{thm:B}
Let \(M\) be a von Neumann algebra, \(1\le p<\infty\), let \(a,b\in L^{2p}(M)\) be positive, and let \(x\in M\). Then
\[
\|ax-xb\|_{2p}^2\le\|x\|\,\|a^2x-xb^2\|_p .
\]
\end{maintheorem}

With \(a=h^{1/2}\) and \(b=k^{1/2}\) this reads \(\|h^{1/2}x-xk^{1/2}\|_{2p}^2\le\|x\|\,\|hx-xk\|_p\), and for \(p=\infty\) it is Theorem~\ref{thm:A} for the square root. In the example \eqref{e:example}, with \(b=a\), both sides are equal. For \(x=1\), \(p=1\) and \(M=B(H)\) this is the inequality of Powers and St\o rmer
\cite[Lemma~4.1]{PS70}. For \(x=1\) and all \(p\ge1\) it is contained in the theorem of Birman, Koplienko and Solomyak on powers, and Kittaneh proved it too (see \cite[p.~434]{KK87}). The last step of our proof is close to an argument of his for lower bounds of \(\|ay+yb\|_p\) \cite{Kit86}. For general \(x\) and all von Neumann algebras Ricard \cite[Lemma~2.4]{Ric15} proved it with the additional factor~\(2\) on the right, for the square root and in a
corresponding form for all exponents between \(0\) and~\(1\). For matrices the smaller factors \(\frac{25}{16}\) and \(8\cdot3^{-3/2}=1.539\ldots\) follow from \cite{BK97} and \cite[Theorem~3.4]{JLM20} (the latter quoted after \cite[pp.~5--6]{Her23}). The case \(p=1\) of Theorem~\ref{thm:B} is in our book \cite[Theorem~6.3.6]{MT26}, with a longer proof. For matrices there is also a version for all unitarily invariant norms, Proposition~\ref{p:squares}.

\subsection{Sums of singular values}

For \(y\in M_n(\CC)\) let \(s_1(y)\ge\dots\ge s_n(y)\) be the singular values. By Ky Fan's dominance theorem \cite[Section~IV.2]{Bha97} the inequality \eqref{e:her0} holds for all unitarily invariant norms if and only if for \(1\le m\le n\) the sum of the \(m\) largest singular values of \(f(a)x-xf(b)\) is at most the sum of the numbers \(f(s_j(ax-xb))\), \(1\le j\le m\).

\begin{maintheorem}\label{thm:C}
Let \(a,b,x\in M_n(\CC)\), \(a,b\ge0\), \(\|x\|\le1\) in the operator norm, and \(N=\|ax-xb\|\). Let
\begin{equation}\label{e:class}
f(t)=\beta t+\int_{(0,\infty)}\log\Bigl(1+\frac tr\Bigr)\dd\omega(r)+\int_{[N,\infty)}\frac t{q+t}\dd\rho(q)\qquad(t\ge0)
\end{equation}
with \(\beta\ge0\) and positive measures \(\omega\) on \((0,\infty)\) and \(\rho\) on \([N,\infty)\) for which the integrals converge. Then
\[
\sum_{j=1}^ms_j\bigl(f(a)x-xf(b)\bigr)\le\sum_{j=1}^mf\bigl(s_j(ax-xb)\bigr)\qquad(1\le m\le n),
\]
and \(\nn{f(a)x-xf(b)}\le\nn{f(|ax-xb|)}\) for every unitarily invariant norm.
\end{maintheorem}

(If \(N=0\), then \(ax=xb\), and all terms are zero.) The functions \eqref{e:class} are operator monotone. Among them are \(\log(1+t)\) and the powers
\[
t^r=\frac{r\sin\pi r}\pi\int_0^\infty\log\Bigl(1+\frac t\lambda\Bigr)\lambda^{r-1}\dd\lambda\qquad(0<r<1).
\]
Since \(\log(1+\frac tr)=\int_0^{1/r}\frac t{1+st}\dd s\), the functions \eqref{e:class} with \(\rho=0\) are the functions \(\beta t+\int_0^\infty\frac t{1+st}h(s)\dd s\) with a nonincreasing function \(h\ge0\). For example \(\frac{t-1}{\log t}\) and \(\log(1+t^r)\) with \(0<r\le1\) belong to them. So Theorem~\ref{thm:C} proves Conjecture~1.8 of \cite{Her23} for these functions and for matrices, for example
\[
\|a^rx-xa^r\|_{p/r}\le\|ax-xa\|_p^r\quad(p\ge r),\qquad\|[\log(1+a),x]\|_1\le\log\det\bigl(1+|[a,x]|\bigr)
\]
for \(\|x\|\le1\), where \(\|y\|_q^q=\Tr|y|^q\). For \(f(t)=t/(1+t)\) it proves the conjecture if \(\|ax-xb\|\le1\). The remaining case of this one function would give the conjecture for all \(f\) (Section~\ref{sec:open}). For \(x=1\) the theorem holds for all nonnegative operator monotone functions and is due to Ando \cite{And88}. For \(2\times2\) matrices with \(a=b\) and general \(x\) Bhatia and Kittaneh proved \eqref{e:her0} with the factor \(1\) for all~\(f\) \cite[Remark~4]{BK97} (quoted after \cite[Example~9.2]{Her23}). Apart from this we know no earlier proof of \eqref{e:her0} with the factor \(1\) for general \(x\) and all unitarily invariant norms, whatever the nonlinear function~\(f\).

The theorem has a version for measurable operators of a semifinite von Neumann algebra, Theorem~\ref{t:sums}; for \(x=1\) this is due to P.~G.~Dodds and T.~K.~Dodds \cite{DD95}. We apply it to the core of an arbitrary von Neumann algebra and get an inequality that contains Theorem~\ref{thm:B}.

\begin{maintheorem}\label{thm:D}
Let \(M\) be a von Neumann algebra, let \(0<r<1\) and \(r\le p<\infty\), let \(h,k\in L^p(M)\) be positive, and let \(x\in M\). Then
\[
\|h^rx-xk^r\|_{p/r}\le\|x\|^{1-r}\,\|hx-xk\|_p^r .
\]
\end{maintheorem}

For \(p=\infty\) this is \eqref{e:powers}, and for \(r=\frac12\) and \(p\ge1\) it is Theorem~\ref{thm:B}. For \(x=1\) it is known (see \cite[Lemma~2.1 and Section~3]{Ric15} and the references there). For general \(x\) Ricard proved it with the additional factor \(2^r\) on the right if \(p\ge1\) \cite[Lemma~2.4]{Ric15}, and with a factor that depends on \(p\) and \(r\) for all \(p>0\) \cite[Proposition~5.1]{Ric18}. Theorem~\ref{thm:D} for \(p>r\), and Theorem~\ref{t:sums} for \(\rho=0\), are also in the second edition of our book \cite[Theorem~8.9.7 and Corollary~8.9.8]{MT26}.

The idea of the proof is that of the second proof of Theorem~\ref{thm:A}. We let \(a_s=a(1+sa)^{-1}\) and look at the singular values of \(a_sx-xb_s\) as functions of~\(s\). The fact that \(a_s\) is large where the commutator is large takes the form of a trace inequality (Lemma~\ref{l:trace}). In it the spectral subspaces of the commutator have weights that increase with the singular value. The singular values themselves need not satisfy the inequality one by one (Example~\ref{x:single}), but the trace inequality shows that certain sums of functions of the singular values decrease in~\(s\).

Theorem~\ref{thm:A} is proved in Section~\ref{sec:proof}. Section~\ref{sec:consequences} has some consequences, for example for unbounded operators and for functionals. Section~\ref{sec:states} contains the second proof for the operator norm, Section~\ref{sec:square} the proof of Theorem~\ref{thm:B}, and Section~\ref{sec:sums} the proofs of Theorems~\ref{thm:C} and~\ref{thm:D}. The last
section says what remains open, and why the approximation of \(f\) by simpler functions, the method of \cite{Her23}, cannot give the factor~\(1\).

This paper was written by an AI system, Claude Opus 5.6 (Anthropic) at effort max. Its results have not yet been reviewed and understood in full by a human reader.

\section{Proof of Theorem~\ref{thm:A}}\label{sec:proof}

In this section \(E\) is a normed bimodule over a \(C^*\)-algebra \(\cA\) with unit.

\begin{lemma}\label{l:two}
Let \(C\ge0\), let \(l_1,l_2\in\cA\) be commuting self-adjoint elements with \(l_1^2+l_2^2\le C\), and let \(r_1,r_2\in\cA\) be commuting self-adjoint elements with \(r_1^2+r_2^2\le C\). Then \(\|l_1yr_1+l_2yr_2\|\le C\|y\|\) for \(y\in E\).
\end{lemma}

\begin{proof}
Let \(w=l_1+\ii l_2\) and \(v=r_1+\ii r_2\). Then \(w^*w=ww^*=l_1^2+l_2^2\), so that \(\|w\|^2\le C\), and likewise \(\|v\|^2\le C\). Since
\[
l_1yr_1+l_2yr_2=\tfrac12\bigl(wyv^*+w^*yv\bigr),
\]
the norm is at most \(\|w\|\,\|y\|\,\|v\|\le C\|y\|\).
\end{proof}

Let \(q=\sqrt2-1\). Then \(q^{-1}=\sqrt2+1\) and \(q^{-1}-q=2\).

\begin{lemma}\label{l:function}
Let \(m(t)=(1+qt+t^2)^{-1}\) for \(t\ge0\). Then
\begin{gather}
\Bigl(\frac{t^2}{q^2}+(1-t)^2\Bigr)\,m(t)^2\le1,\label{e:one}\\
\bigl(\sqrt2-m(t)\bigr)^2\le q\,(2t+q).\label{e:two}
\end{gather}
\end{lemma}

\begin{proof}
Let \(D=1+qt+t^2\). After multiplication by \(D^2\) the two inequalities follow from the identities
\begin{align*}
D^2-\frac{t^2}{q^2}-(1-t)^2&=t(1-t)^2\,\bigl(2\sqrt2+t\bigr),\\
q(2t+q)D^2-\bigl(\sqrt2D-1\bigr)^2&=t(1-t)^2\,\bigl((6\sqrt2-8)+(9-6\sqrt2)t+(2\sqrt2-2)t^2\bigr),
\end{align*}
in which all coefficients of the last factors are positive.
\end{proof}

\begin{proposition}\label{p:key}
Let \(a,b\in\cA\) be positive, \(K=\max(\|a\|,\|b\|)\), \(x\in E\) and \(y=ax-xb\). For all \(\tau>0\) and \(h\ge0\)
\[
\|y-h(a^2x-xb^2)\|\le(1-2\tau h)\|y\|+\tau^2h\|x\|+2h^2(K+2\tau)^2\|y\| .
\]
\end{proposition}

\begin{proof}
If we replace \(a,b,h\) by \(a/\tau,b/\tau,\tau h\) and multiply by \(\tau\), we see that it is enough to treat the case \(\tau=1\).

\emph{The small part.} Let \(z=q^{-1}m(a)\,y\,m(b)\). With the functions \(p(t)=q^{-1}t\,m(t)\) and \(r(t)=(1-t)\,m(t)\) we have
\[
z=q^{-1}m(a)(ax-xb)m(b)=p(a)\,x\,r(b)-r(a)\,x\,p(b),
\]
because \(ax(1-b)-(1-a)xb=ax-xb\). By \eqref{e:one} \(p^2+r^2\le1\), and Lemma~\ref{l:two} gives \(\|z\|\le\|x\|\).

\emph{The large part.} Let \(n(t)=m(t)-\frac1{\sqrt2}\) and \(R(t)=t+\frac1{\sqrt2q}m(t)-\frac1{4q}\). We insert \(m=n+\frac1{\sqrt2}\) in the definition of \(z\) and get
\[
ay+yb+z=R(a)\,y+y\,R(b)+q^{-1}n(a)\,y\,n(b).
\]
By \eqref{e:two}
\begin{equation}\label{e:large}
2R-\frac{n^2}q=2t+\frac1q-\frac1q\bigl(\sqrt2-m\bigr)^2\ge2t+\frac1q-(2t+q)=2 .
\end{equation}
Hence \((1-hR)^2+\frac hqn^2=1-h\bigl(2R-\frac{n^2}q\bigr)+h^2R^2\le1-2h+h^2R^2\). On the interval \([0,K]\) we have \(|R|\le K+2\), because \(0<m\le1\). So Lemma~\ref{l:two} with \(l_1=1-hR(a)\), \(l_2=(h/q)^{1/2}n(a)\), \(r_1=1-hR(b)\) and \(r_2=-(h/q)^{1/2}n(b)\) shows that
\begin{align*}
\|y-h(ay+yb+z)\|&=\bigl\|(1-hR(a))\,y\,(1-hR(b))-\tfrac hq\,n(a)\,y\,n(b)-h^2R(a)\,y\,R(b)\bigr\|\\
&\le\bigl(1-2h+2h^2(K+2)^2\bigr)\|y\| .
\end{align*}

Since \(a^2x-xb^2=ay+yb=(ay+yb+z)-z\), the two parts together give the proposition.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:A}]
Both sides of \eqref{e:main} are multiplied by \(|\lambda|\) if \(x\) is replaced by \(\lambda x\). So let \(\|x\|=1\).

\emph{Step 1: the functions \(f_s\).} For \(s\ge0\) let \(f_s(t)=t/(1+st)\), \(a_s=f_s(a)\), \(b_s=f_s(b)\) and \(N(s)=\|a_sx-xb_s\|\). We show that
\begin{equation}\label{e:riccati}
N(s)\le\frac{N(0)}{1+sN(0)} .
\end{equation}
Let \(K=\max(\|a\|,\|b\|)\). Then \(\|a_s\|,\|b_s\|\le K\) and \(N(s)\le2K\). For \(s,h\ge0\) we have
\begin{equation}\label{e:difference}
a_s-a_{s+h}=h\,a_sa_{s+h},\qquad\|a_{s+h}-(a_s-ha_s^2)\|=h\,\|a_s(a_s-a_{s+h})\|\le h^2K^3,
\end{equation}
and the same for \(b\). The first formula shows that \(N\) is Lipschitz continuous. By the second one and Proposition~\ref{p:key} for \(a_s\) and \(b_s\) with \(\tau=N(s)\)
\[
N(s+h)\le(1-2N(s)h)N(s)+N(s)^2h+O(h^2)=N(s)-hN(s)^2+O(h^2)
\]
if \(N(s)>0\). So \(N'\le-N^2\) at every \(s\) at which \(N\) is differentiable and positive, and \(N\) is differentiable almost everywhere.

If \(N(s)=0\) for some \(s\), then \(a_sx=xb_s\), and so \(g(a_s)x=xg(b_s)\) for all polynomials \(g\) and for all continuous functions~\(g\). In particular \(ax=xb\), and there is nothing to prove. Otherwise \(1/N\) is Lipschitz continuous on bounded intervals, and its derivative is at least \(1\) almost everywhere. So
\(1/N(s)\ge s+1/N(0)\), and this is~\eqref{e:riccati}.

\emph{Step 2: all \(f\).} By L\"owner's theorem \cite{Loe34}, \cite[Chapter~V]{Bha97} there are \(\beta\ge0\) and a positive measure \(\mu\) on \((0,\infty)\) with \(\int\frac\lambda{1+\lambda}\dd\mu(\lambda)<\infty\) and
\[
f(t)=f(0)+\beta t+\int_{(0,\infty)}\frac{\lambda t}{\lambda+t}\dd\mu(\lambda)\qquad(t\ge0).
\]
Here \(\frac{\lambda t}{\lambda+t}=f_{1/\lambda}(t)\le(1+t)\frac\lambda{1+\lambda}\). So the integrals for \(f(a)\) and \(f(b)\) converge in norm, and with \(N=\|ax-xb\|\) and \eqref{e:riccati}
\begin{align*}
\|f(a)x-xf(b)\|&\le\beta N+\int_{(0,\infty)}\|f_{1/\lambda}(a)x-xf_{1/\lambda}(b)\|\dd\mu(\lambda)\\
&\le\beta N+\int_{(0,\infty)}f_{1/\lambda}(N)\dd\mu(\lambda)=f(N)-f(0).\qedhere
\end{align*}
\end{proof}

\begin{remark}\label{r:function}
The two conditions of Lemma~\ref{l:function} are equalities at \(t=0\) and at \(t=1\). There the example \eqref{e:example} with \(N=1\) leaves no choice: if a term \(z=k(a)yk(b)\) is to have the two properties that we need, for all \(x\) and all \(y\) respectively, then \(k(0)k(1)=1\) and \(k(0)^2-k(1)^2=2\), that is,
\(k(0)^2=\sqrt2+1\) and \(k(1)^2=\sqrt2-1\). Between these points there is some freedom. We found the form of \(z\) with the help of numerical solutions of the corresponding problem for Schur multipliers.
\end{remark}

\section{Consequences}\label{sec:consequences}

\subsection{Functionals}

Let \(\varphi\) be a state of a \(C^*\)-algebra \(\cA\) with unit, and let \((a\varphi)(y)=\varphi(ya)\) and \((\varphi a)(y)=\varphi(ay)\). Theorem~\ref{thm:A} for the dual space of \(\cA\) says that
\[
\|f(a)\varphi-\varphi f(a)\|\le f\bigl(\|a\varphi-\varphi a\|\bigr)-f(0)\qquad(a\ge0).
\]
So if a positive element almost commutes with a state, then so does its square root: \(\|[a^{1/2},\varphi]\|\le\|[a,\varphi]\|^{1/2}\).

\subsection{Elements with a lower bound}

\begin{corollary}\label{c:lower}
Let \(E\) be a normed bimodule over a \(C^*\)-algebra \(\cA\) with unit, \(x\in E\) with \(\|x\|\le1\), \(\varepsilon\ge0\), and \(a,b\in\cA\) with \(a\ge\varepsilon\) and \(b\ge\varepsilon\). If \(f\) is operator monotone on \([\varepsilon,\infty)\), then \(\|f(a)x-xf(b)\|\le f(\varepsilon+\|ax-xb\|)-f(\varepsilon)\). For example, for \(\varepsilon>0\)
\[
\|(\log a)x-x\log b\|\le\log\Bigl(1+\frac{\|ax-xb\|}\varepsilon\Bigr) .
\]
\end{corollary}

\begin{proof}
Apply Theorem~\ref{thm:A} to \(a-\varepsilon\), \(b-\varepsilon\) and the function \(t\mapsto f(\varepsilon+t)\).
\end{proof}

\subsection{Unbounded operators}

\begin{corollary}\label{c:unbounded}
Let \(A\) be a positive self-adjoint operator on a Hilbert space \(H\), and let \(x\ne0\) be a bounded operator on \(H\) that maps the domain of \(A\) into itself and for which \(Ax-xA\) is bounded on this domain, with the norm \(N\). Let \(f\) be an operator monotone function on
\([0,\infty)\). Then \(x\) maps the domain of \(f(A)\) into itself, and
\[
\|(f(A)x-xf(A))\zeta\|\le\|x\|\,\bigl(f(N/\|x\|)-f(0)\bigr)\|\zeta\|
\]
for \(\zeta\) in the domain of \(f(A)\). In particular \(\|[A^r,x]\|\le\|x\|^{1-r}\|[A,x]\|^r\) for \(0<r\le1\).
\end{corollary}

\begin{proof}
We may assume \(f(0)=0\). For \(s>0\) the operator \(A_s=f_s(A)=s^{-1}(1-(1+sA)^{-1})\) is bounded, and
\[
A_sx-xA_s=(1+sA)^{-1}(Ax-xA)(1+sA)^{-1} .
\]
So \(\|[A_s,x]\|\le N\), and \(\|[f(A_s),x]\|\le C\) with \(C=\|x\|f(N/\|x\|)\) by Theorem~\ref{thm:A}. For \(\zeta\) in the domain of \(f(A)\) the vectors \(f(A_s)\zeta\) converge to \(f(A)\zeta\) as \(s\to0\), because \(0\le f\circ f_s\le f\) and \(f\circ f_s\to f\) pointwise.
Hence for \(\zeta,\eta\) in this domain
\[
|\langle x\zeta,f(A)\eta\rangle-\langle xf(A)\zeta,\eta\rangle|=\lim_{s\to0}|\langle[f(A_s),x]\zeta,\eta\rangle|\le C\|\zeta\|\|\eta\| .
\]
So \(\eta\mapsto\langle x\zeta,f(A)\eta\rangle\) is bounded, that is, \(x\zeta\) belongs to the domain of the self-adjoint operator \(f(A)\), and the inequality follows.
\end{proof}

An example is the absolute value \(|D|\) of the operator of a spectral triple \((\cA,H,D)\) in noncommutative geometry. If \(x\in\cA\) maps the domain of \(|D|\) into itself and \([|D|,x]\) is bounded, then all \([|D|^r,x]\) with \(0<r<1\) are bounded, and
\(\|[|D|^r,x]\|\le\|x\|^{1-r}\|[|D|,x]\|^r\).

\section{The operator norm: a second proof}\label{sec:states}

In this section the bimodule is \(\cA\) itself. As in Step~1 below we can pass to \(2\times2\) matrices and assume that \(a=b\) and that \(x\) is self-adjoint. We give another proof of the inequality \(N'\le-N^2\), on which the proof of Theorem~\ref{thm:A} rests. It shows that \(a\) must be large where the commutator is large.

\begin{lemma}[Bernstein, Szeg\H o, Duffin and Schaeffer]\label{l:bs}
Let \(g\) be an entire function that is real on the real axis. Suppose that there are constants \(K\) and \(N\) with \(|g(z)|\le K\ee^{2|\Img z|}\) for \(z\in\CC\) and \(|g(t)|\le N\) for \(t\in\RR\). Then
\begin{equation}\label{e:bs}
g'(t)^2+4g(t)^2\le4N^2\qquad(t\in\RR).
\end{equation}
If \(N>0\) and \(g(0)=N\cos\alpha\) with \(0\le\alpha\le\pi\), then \(g(t)\ge N\cos(\alpha+2|t|)\) for all \(t\in\RR\) with \(\alpha+2|t|\le\pi\).
\end{lemma}

\begin{proof}
The inequality \eqref{e:bs} is \cite[Theorem~II]{DS37}. Here is a short proof. Let \(t\in\RR\) and \(0<\theta<\pi\). The function
\[
z\longmapsto\frac{g\bigl(t+\frac{z-\theta}2\bigr)}{(z-\theta)^2\sin z}
\]
has a double pole at \(\theta\) and simple poles at the points \(k\pi\), \(k\in\ZZ\) (some of these points may be removable singularities). On the boundary of the square with the corners \((n+\frac12)\pi(\pm1\pm\ii)\) we have
\(|\sin z|\ge\frac14\ee^{|\Img z|}\). So the integral over this boundary is at most a constant times \(\frac1n\), and the sum of all residues is \(0\). After multiplication by \(\sin^2\theta\) this is the formula
\[
\tfrac12g'(t)\sin\theta-g(t)\cos\theta=\sum_{k\in\ZZ}(-1)^{k+1}\frac{\sin^2\theta}{(k\pi-\theta)^2}\,g\Bigl(t+\frac{k\pi-\theta}2\Bigr).
\]
Since \(\sum_k(k\pi-\theta)^{-2}=(\sin\theta)^{-2}\), the right side is at most \(N\) in absolute value. If \(g'(t)\ne0\), we can choose \(\theta\) such that \((\sin\theta,-\cos\theta)\) is a real multiple of \((\frac12g'(t),g(t))\), and we get \eqref{e:bs}.
If \(g'(t)=0\), then \eqref{e:bs} is trivial.

Now let \(g(0)=N\cos\alpha\). If \(g\) is constant, then the last statement is clear, because the cosine is decreasing on \([0,\pi]\). Otherwise the zeros of \(N^2-g(t)^2\) on the real axis are isolated. The function \(h(t)=\arccos(g(t)/N)\) is continuous, and outside of these
points \(|h'|=|g'|(N^2-g^2)^{-1/2}\le2\) by \eqref{e:bs}. As \(h(0)=\alpha\), we get \(h(t)\le\alpha+2|t|\), and hence \(g(t)=N\cos h(t)\ge N\cos(\alpha+2|t|)\) if \(\alpha+2|t|\le\pi\).
\end{proof}

\begin{lemma}\label{l:key}
Let \(\cA\) be a \(C^*\)-algebra with unit, \(x\in\cA\) self-adjoint with \(\|x\|\le1\), \(b\in\cA\) positive, and \(c=\ii[x,b]\). If \(\omega\) is a state of \(\cA\) with \(\omega(c)=\|c\|\), then \(\omega(b)\ge\frac12\|c\|\).
\end{lemma}

\begin{proof}
We may assume that \(c\ne0\). Let \(F(t)=\omega(\ee^{\ii tx}b\ee^{-\ii tx})\). Then \(F(t)\ge0\) for \(t\in\RR\), and \(F'=g\) with \(g(z)=\omega(\ee^{\ii zx}c\ee^{-\ii zx})\). The function \(g\) is entire and satisfies \(|g(z)|\le\|c\|\ee^{2|\Img z|}\), because \(\|x\|\le1\). It is real on
\(\RR\), and there \(|g(t)|\le\|c\|=g(0)\). By Lemma~\ref{l:bs} with \(\alpha=0\)
\[
\omega(b)=F(0)=F(-\tfrac\pi4)+\int_{-\pi/4}^0g(t)\dd t\ge\int_{-\pi/4}^0\|c\|\cos2t\dd t=\tfrac12\|c\| .\qedhere
\]
\end{proof}

\begin{proof}[Second proof of Theorem~\ref{thm:A} for the operator norm]
\emph{Step 1: one self-adjoint \(x\).} We may assume that \(\|x\|=1\). In the \(2\times2\) matrices over \(\cA\) let \(\tilde a=\bigl(\begin{smallmatrix}a&0\\0&b\end{smallmatrix}\bigr)\) and \(\tilde x=\bigl(\begin{smallmatrix}0&x\\x^*&0\end{smallmatrix}\bigr)\). Then \(\tilde a\ge0\),
\(\tilde x\) is self-adjoint with norm \(1\), and
\[
[f(\tilde a),\tilde x]=\begin{pmatrix}0&y\\-y^*&0\end{pmatrix}\qquad\text{with }y=f(a)x-xf(b),
\]
so that \(\|[f(\tilde a),\tilde x]\|=\|f(a)x-xf(b)\|\). This holds also for the function \(f(t)=t\). So it is enough to prove that \(\|[f(a),x]\|\le f(\|[a,x]\|)-f(0)\) for \(a\ge0\) and \(x=x^*\), \(\|x\|\le1\).

\emph{Step 2: the functions \(f_s\).} Let \(a_s=f_s(a)\), \(c_s=\ii[x,a_s]\) and \(N(s)=\|c_s\|\). For \(0\le r<s\) we have \(a_r-a_s=(s-r)\,a_ra_s\), and hence
\begin{equation}\label{e:differencec}
c_r-c_s=(s-r)\,\ii[x,a_ra_s]=(s-r)(c_ra_s+a_rc_s) .
\end{equation}
There is a state \(\omega\) with \(|\omega(c_s)|=N(s)\), and we may assume that \(\omega(c_s)=N(s)\), because the numbers \(N(r)\) do not change if \(x\) is replaced by \(-x\). Then \(N(s)-c_s\) is a positive element at which \(\omega\) vanishes, and the inequality of Cauchy and Schwarz gives
\(\omega(yc_s)=\omega(c_sy)=N(s)\omega(y)\) for all \(y\in\cA\). By \eqref{e:differencec}, for \(r\) tending to \(s\) from below,
\[
N(r)\ge\omega(c_r)=N(s)+(s-r)\bigl(\omega(c_ra_s)+N(s)\omega(a_r)\bigr)=N(s)+2(s-r)N(s)\omega(a_s)+o(s-r) .
\]
Lemma~\ref{l:key} with \(b=a_s\) says that \(2\omega(a_s)\ge N(s)\). So \(N'(s)\le-N(s)^2\) at every \(s>0\) at which \(N\) is differentiable, and the rest is as in the first proof.
\end{proof}

In the example \eqref{e:example} the vector \(\frac1{\sqrt2}(1,\ii)\) gives the state \(\omega\), and in the proof of Lemma~\ref{l:key} we have \(F(t)=\frac N2(1+\sin2t)\). So \(\omega(a)=F(0)\) is exactly \(\frac N2\).

Lemma~\ref{l:key} can be extended to all states.

\begin{corollary}\label{c:speed}
Let \(a\ge0\) and \(x=x^*\) be elements of a \(C^*\)-algebra with unit, \(\|x\|\le1\), and \(N=\|[a,x]\|\). If \(\omega\) is a state with \(\varepsilon=\omega(a)\le\frac N2\), then
\[
|\omega(\ii[a,x])|\le2\sqrt{\varepsilon(N-\varepsilon)} .
\]
\end{corollary}

\begin{proof}
Let \(N>0\) and \(c=\ii[x,a]\). Replacing \(x\) by \(-x\) if necessary, we have \(\omega(c)=N\cos\alpha\) with \(0\le\alpha\le\frac\pi2\). Let \(F\) and \(g\) be as in the proof of Lemma~\ref{l:key}, with \(b=a\), and let \(T=\frac12(\frac\pi2-\alpha)\). By Lemma~\ref{l:bs}
\[
\varepsilon=F(0)\ge\int_{-T}^0g(t)\dd t\ge\int_{-T}^0N\cos(\alpha-2t)\dd t=\tfrac N2(1-\sin\alpha).
\]
So \(\sin\alpha\ge1-\frac{2\varepsilon}N\ge0\), and \(\cos^2\alpha\le1-\bigl(1-\frac{2\varepsilon}N\bigr)^2=\frac{4\varepsilon(N-\varepsilon)}{N^2}\).
\end{proof}

In the language of quantum mechanics \(a\) is a Hamiltonian whose ground state has the energy \(0\), \(x\) is an observable with values between \(-1\) and \(1\), the number \(\omega(\ii[a,x])\) is the velocity of its expectation in the state \(\omega\), and \(N\) is the largest velocity that occurs in any
state. The corollary says that the expectation moves slowly in a state whose mean energy \(\varepsilon\) is small compared with~\(N\). In the example \eqref{e:example} the vectors \((\cos t,\ii\sin t)\) with \(\cos^2t\le\frac12\) give equality. Other bounds in which the mean energy limits the speed of the evolution are
due to Margolus and Levitin \cite{ML98} for states and to Nasr \cite{Nas26} for observables.

\section{Square roots}\label{sec:square}

We use the following facts about the spaces \(L^q(M)\) of Haagerup \cite{Haa79,Ter81}, \(0<q\le\infty\), \(L^\infty(M)=M\). Their elements are operators, and products and adjoints are defined in the natural way. A self-adjoint \(d\in L^q(M)\) has positive and negative parts \(d_\pm\in L^q(M)\) with
\(d=d_+-d_-\) and \(d_+d_-=0\). For a positive \(k\in L^q(M)\) and \(r>0\) the power \(k^r\) belongs to \(L^{q/r}(M)\). On \(L^1(M)\) there is a positive linear functional \(\tr\) with \(\|k\|_q=(\tr|k|^q)^{1/q}\) for \(q<\infty\). H\"older's inequality holds, and \(\tr(kl)=\tr(lk)\) for
\(k\in L^q(M)\) and \(l\in L^{q'}(M)\) with \(\frac1q+\frac1{q'}=1\), and this number is positive if \(k\) and \(l\) are positive. The space of the \(2\times2\) matrices over \(L^q(M)\) is \(L^q(M_2(M))\), and \(\tr\) is the sum of the traces of the diagonal entries. For \(M=B(H)\) all this is
elementary, with Schatten classes and the ordinary trace.

\begin{proof}[Proof of Theorem~\ref{thm:B}]
We may assume that \(\|x\|=1\). As before let \(\tilde a=\bigl(\begin{smallmatrix}a&0\\0&b\end{smallmatrix}\bigr)\in L^{2p}(M_2(M))\) and \(\tilde x=\bigl(\begin{smallmatrix}0&x\\x^*&0\end{smallmatrix}\bigr)\in M_2(M)\), and put
\[
d=\ii[\tilde x,\tilde a]\in L^{2p}(M_2(M)),\qquad z=\ii[\tilde x,\tilde a^2]=d\tilde a+\tilde ad\in L^p(M_2(M)).
\]
These are self-adjoint elements with zeros on the diagonal. With the unitary element \(u=\bigl(\begin{smallmatrix}1&0\\0&-1\end{smallmatrix}\bigr)\) we have \(udu^*=-d\), so that \(ud_+u^*=d_-\), and likewise \(uz_+u^*=z_-\). Hence \(\tr d_+^{2p}=\tr d_-^{2p}\). If \(y=ax-xb\), then
\(|d|=\bigl(\begin{smallmatrix}|y^*|&0\\0&|y|\end{smallmatrix}\bigr)\), and therefore \(2\tr d_+^{2p}=\tr|d|^{2p}=2\|y\|_{2p}^{2p}\). So
\[
\|ax-xb\|_{2p}=\|d_+\|_{2p},\qquad\text{and in the same way}\qquad\|a^2x-xb^2\|_p=\|z_+\|_p .
\]

Let \(k=d_+^{2p-1}\). This is a positive element of \(L^q(M_2(M))\) with \(\frac1q+\frac1{2p}=1\), and \(\|k\|_q\|d_\pm\|_{2p}=\tr d_+^{2p}=:N\). Let
\[
F(t)=\tr(k\,\ee^{\ii t\tilde x}\tilde a\,\ee^{-\ii t\tilde x}),\qquad g(t)=F'(t)=\tr(k\,\ee^{\ii t\tilde x}d\,\ee^{-\ii t\tilde x}) .
\]
Then \(F(t)\ge0\) for \(t\in\RR\). The function \(g\) extends to an entire function with \(|g(z)|\le\|k\|_q\|d\|_{2p}\ee^{2|\Img z|}\). For \(t\in\RR\) it is the difference of the two numbers \(\tr(k\,\ee^{\ii t\tilde x}d_\pm\ee^{-\ii t\tilde x})\), and by positivity and H\"older's inequality both
lie between \(0\) and~\(N\). So \(|g(t)|\le N\). Moreover \(g(0)=\tr(kd)=\tr d_+^{2p}=N\). As in the proof of Lemma~\ref{l:key} we get \(F(0)\ge\frac12N\), that is
\begin{equation}\label{e:keylp}
2\tr(k\tilde a)\ge\tr d_+^{2p} .
\end{equation}

Now let \(e=d_+^{2p-2}\) if \(p>1\), and let \(e\) be the support projection of \(d_+\) if \(p=1\). Then \(ed=de=k\), and with the trace property
\[
\tr(ez)=\tr(ed\tilde a)+\tr(e\tilde ad)=\tr(k\tilde a)+\tr(\tilde ade)=2\tr(k\tilde a).
\]
Since \(e\ge0\), we have \(\tr(ez)\le\tr(ez_+)\le\|e\|_{p'}\|z_+\|_p\) with \(\frac1p+\frac1{p'}=1\), and \(\|e\|_{p'}=(\tr d_+^{2p})^{1-1/p}\) if \(p>1\) and \(\|e\|_\infty\le1\) if \(p=1\). Together with \eqref{e:keylp} this gives
\[
\|d_+\|_{2p}^{2p}=\tr d_+^{2p}\le\|d_+\|_{2p}^{2p-2}\,\|z_+\|_p ,
\]
and so \(\|ax-xb\|_{2p}^2\le\|a^2x-xb^2\|_p\).
\end{proof}

\begin{remark}\label{r:l1}
Let \(p=1\) and let \(\varphi,\psi\) be positive normal functionals on \(M\), represented by the vectors \(\xi_\varphi,\xi_\psi\) in the natural cone of the standard form of \(M\). Let \((x\varphi)(y)=\varphi(yx)\), \((\psi x)(y)=\psi(xy)\) and \(\xi x=Jx^*J\xi\). Then \(L^1(M)=M_*\), and the theorem says that
\[
\|x\xi_\varphi-\xi_\psi x\|^2\le\|x\|\,\|x\varphi-\psi x\| .
\]
So an element of the unit ball of \(M\) that almost commutes with \(\varphi\) in the norm of \(M_*\) also almost commutes with \(\xi_\varphi\), with an explicit and optimal estimate. For \(x=1\) the inequality is due to Araki \cite[Theorem~4\,(8)]{Ara74}, who states it for algebras with a cyclic and separating vector.
\end{remark}

\begin{remark}\label{r:iterate}
If one applies Theorem~\ref{thm:B} repeatedly, one obtains the inequality of Theorem~\ref{thm:D} for \(p\ge1\) and the exponents \(r=2^{-n}\). For the other exponents we need the method of the next section.
\end{remark}

\subsection*{Matrices}

For matrices there is a version of Theorem~\ref{thm:B} for all unitarily invariant norms. For \(x=1\) it follows from the theorems of Birman, Koplienko and Solomyak \cite{BKS75} and of Ando \cite{And88}, because weak majorization of nonnegative sequences is preserved by squaring. For unitary \(x\) and \(a=b\) it is an inequality of Kittaneh for the polar decomposition \cite{Kit02}: \(\nn{\,|up-pu|^2\,}\le\nn{y^*y-yy^*}\) for \(y=up\). 
\begin{proposition}\label{p:squares}
Let \(a,b\in M_n(\CC)\) be positive, and let \(x\in M_n(\CC)\) with \(\|x\|\le1\) in the operator norm. Then
\[
\sum_{j=1}^ms_j(ax-xb)^2\le\sum_{j=1}^ms_j(a^2x-xb^2)\qquad(1\le m\le n),
\]
and \(\nn{\,|ax-xb|^2\,}\le\nn{a^2x-xb^2}\) for every unitarily invariant norm.
\end{proposition}

\begin{proof}
Let \(\tilde a\) and \(\tilde x\) be as above, now \(2n\times2n\) matrices, and let \(d=\ii[\tilde x,\tilde a]\) and \(z=\ii[\tilde x,\tilde a^2]=d\tilde a+\tilde ad\). The eigenvalues of \(d\) are the numbers \(\pm s_j(ax-xb)\), and those of \(z\) are the numbers \(\pm s_j(a^2x-xb^2)\). Let \(\eta_1,\eta_2,\dots\) be
orthonormal eigenvectors of \(d\) for the eigenvalues \(\lambda_1\ge\lambda_2\ge\cdots\), and let \(P_k\) be the projection onto the span of \(\eta_1,\dots,\eta_k\), where \(k\le n\). We claim that
\begin{equation}\label{e:kyfan}
2\Tr(\tilde aP_k)\ge\Tr(dP_k)=\lambda_1+\dots+\lambda_k .
\end{equation}
Let \(F(t)=\Tr(P_k\ee^{\ii t\tilde x}\tilde a\ee^{-\ii t\tilde x})\ge0\) and \(g(t)=F'(t)=\Tr(P_k\ee^{\ii t\tilde x}d\ee^{-\ii t\tilde x})\). The \(k\) smallest eigenvalues of \(d\) are \(-\lambda_1,\dots,-\lambda_k\). So by Ky Fan's maximum principle \cite[Chapter~II]{Bha97} \(\Tr(P'd)\) lies between
\(-(\lambda_1+\dots+\lambda_k)\) and \(\lambda_1+\dots+\lambda_k\) for every projection \(P'\) of rank \(k\). Hence \(|g(t)|\le g(0)\) for \(t\in\RR\), and as in the proof of Lemma~\ref{l:key} we get \(F(0)\ge\frac12g(0)\).

Let \(m\le n\), \(\lambda'_k=\lambda_k\) for \(k\le m\), and \(\lambda'_{m+1}=0\). Then \(dP_m=\sum_{k=1}^m(\lambda'_k-\lambda'_{k+1})P_k\) with coefficients \(\ge0\), and by \eqref{e:kyfan}
\[
\Tr(zP_m)=2\Tr(\tilde adP_m)\ge\sum_{k=1}^m(\lambda'_k-\lambda'_{k+1})(\lambda_1+\dots+\lambda_k)=\sum_{j=1}^m\lambda_j^2 .
\]
By Ky Fan's maximum principle \(\Tr(zP_m)\) is at most the sum of the \(m\) largest eigenvalues of \(z\). This is the first statement. The second one follows from it by Ky Fan's dominance theorem \cite[Section~IV.2]{Bha97}.
\end{proof}

\section{Sums of singular values}\label{sec:sums}

\subsection{The theorem for semifinite algebras}

Let \(\mathcal N\) be a von Neumann algebra with a faithful normal semifinite trace \(\tau\). For a \(\tau\)-measurable operator \(y\) let \(\mu_t(y)\), \(t>0\), be its generalized singular values in the sense of Fack and Kosaki \cite[Definition~2.1]{FK86}. For \(\mathcal N=M_n(\CC)\) with the ordinary trace \(\mu_t(y)=s_j(y)\) if \(j-1\le t<j\le n\), and \(\mu_t(y)=0\) if \(t\ge n\). We call \(y\) \emph{\(\tau\)-compact} if \(\mu_t(y)\to0\) as \(t\to\infty\); this means that the spectral projections of \(|y|\) for the intervals \((\lambda,\infty)\) with \(\lambda>0\) have finite traces.

\begin{theorem}\label{t:sums}
Let \(a\) and \(b\) be positive \(\tau\)-measurable operators, and let \(x\in\mathcal N\) with \(\|x\|\le1\). Suppose that \(y=ax-xb\) is \(\tau\)-compact. Let \(f\) be a function of the form \eqref{e:class} with \(N=\|y\|\in[0,\infty]\), where the last integral is omitted if \(N=\infty\). Then
\begin{equation}\label{e:sums}
\int_0^T\mu_t\bigl(f(a)x-xf(b)\bigr)\dd t\le\int_0^Tf\bigl(\mu_t(y)\bigr)\dd t\qquad(T>0).
\end{equation}
\end{theorem}

For matrices and \(T=1,2,\dots,n\) this is the first statement of Theorem~\ref{thm:C}, and the second one follows from it by Ky Fan's dominance theorem.

We use the following facts from \cite{FK86} on \(\tau\)-measurable operators \(y,z\).
\begin{enumerate}[label=(\roman*),leftmargin=*]
\item \(\mu_t(y)=\mu_t(y^*)=\mu_t(|y|)\) and \(\mu_t(vyw)\le\|v\|\,\|w\|\,\mu_t(y)\) for \(v,w\in\mathcal N\). If \(y-z\) is bounded, then \(|\mu_t(y)-\mu_t(z)|\le\|y-z\|\). If \(0\le y\le z\), then \(\mu_t(y)\le\mu_t(z)\) (Lemma~2.5).
\item If \(g\) is continuous and nondecreasing on \([0,\infty)\) with \(g(0)=0\), then \(\mu_t(g(|y|))=g(\mu_t(y))\) and \(\tau(g(|y|))=\int_0^\infty g(\mu_t(y))\dd t\) (Lemma~2.5, Corollary~2.8).
\item \(\int_0^T\mu_t(y+z)\dd t\le\int_0^T\mu_t(y)\dd t+\int_0^T\mu_t(z)\dd t\) (Theorem~4.4).
\item If \(\int_0^\infty\mu_t(y)\mu_t(z)\dd t<\infty\), then \(|\tau(yz)|\) is at most this integral (Theorem~4.2).
\item If \(y_n\to y\) in the measure topology, then \(\mu_t(y)\le\liminf_n\mu_t(y_n)\) (Lemma~3.4).
\item If \(z\in\mathcal N\) is self-adjoint, \(y\ge0\) and \(z\le y\), then \(\mu_t(z_+)\le\mu_t(y)\). For with the projection \(e=1_{(0,\infty)}(z)\) we have \(z_+=eze\le eye\), and (i) applies.
\end{enumerate}

\subsection{Reductions}\label{sec:reductions}

\emph{It is enough to prove \eqref{e:sums} for bounded \(a\) and \(b\) and for the two functions \(\log(1+t)\), without a condition on \(N\), and \(\frac t{1+t}\), for \(N\le1\).} If we apply these cases to \(a/r\) and \(b/r\), we get the functions \(\log(1+\frac tr)\) with \(r>0\) and \(\frac t{r+t}\) with \(r\ge N\). If \(a\) and \(b\) are bounded and \(f\) is as in \eqref{e:class}, then the integrals for \(f(a)\) and \(f(b)\) converge in norm, because
\[
\log\Bigl(1+\frac tr\Bigr)\le\max(1,t)\log\Bigl(1+\frac1r\Bigr),\qquad\frac t{q+t}\le\frac{\max(1,t)}{1+q} .
\]
By (iii) \(z\mapsto\int_0^T\mu_t(z)\dd t\) is a norm on \(\mathcal N\), and it is at most \(T\|z\|\). So we can integrate the inequalities for the single functions, and we get \eqref{e:sums} for~\(f\).

If \(a\) and \(b\) are not bounded, let \(a_n=a(1+\frac an)^{-1}\) and \(b_n=b(1+\frac bn)^{-1}\). Since \(a_n=n-n(1+\frac an)^{-1}\),
\begin{equation}\label{e:resolvent}
a_nx-xb_n=\bigl(1+\tfrac an\bigr)^{-1}(ax-xb)\bigl(1+\tfrac bn\bigr)^{-1},
\end{equation}
and so \(\mu_t(a_nx-xb_n)\le\mu_t(y)\). The functions \(f(t)-f\bigl(\frac{nt}{n+t}\bigr)\) converge to \(0\) uniformly on bounded sets. Hence \(f(a_n)\to f(a)\) and \(f(b_n)\to f(b)\) in the measure topology, and \eqref{e:sums} follows from (v) and Fatou's lemma.

So let \(a\) and \(b\) be bounded. We may replace \(\mathcal N\) by \(\mathcal N\mathbin{\overline\otimes}L^\infty(0,1)\), which has no minimal projections and in which the elements \(y\otimes1\) have the same generalized singular values as~\(y\). Then we pass to the algebra of the \(2\times2\) matrices with the trace \(\tau(y_{11})+\tau(y_{22})\), and to
\[
\tilde a=\begin{pmatrix}a&0\\0&b\end{pmatrix},\qquad\tilde x=\begin{pmatrix}0&x\\x^*&0\end{pmatrix},\qquad u=\begin{pmatrix}1&0\\0&-1\end{pmatrix},\qquad\ii[\tilde x,\tilde a]=\begin{pmatrix}0&-\ii y\\\ii y^*&0\end{pmatrix}.
\]
Let \(z\) be a self-adjoint element with \(uzu=-z\). Then \(uz_+u=z_-\), so that \(z_+\) and \(z_-\) have the same generalized singular values, and \(\mu_t(z_+)=\mu_{2t}(z)\). For \(z=\ii[\tilde x,\tilde a]\) we have \(\mu_{2t}(z)=\mu_t(y)\), because \(|z|\) is the diagonal matrix with the entries \(|y^*|\) and \(|y|\). The same is true with \(f(\tilde a)\) in place of \(\tilde a\) and \(f(a)x-xf(b)\) in place of~\(y\).

We write \(\mathcal N\), \(a\) and \(x\) again for the new algebra and the new elements. So from now on \(\mathcal N\) has no minimal projections, \(a\ge0\) is bounded, \(x=x^*\), \(\|x\|\le1\), \(u\in\mathcal N\) is a self-adjoint unitary element with \(uxu=-x\) and \(uau=a\), and \(d_0=\ii[x,a]\) is \(\tau\)-compact. We have to show that
\begin{equation}\label{e:plus}
\int_0^T\mu_t\bigl((\ii[x,f(a)])_+\bigr)\dd t\le\int_0^Tf\bigl(\mu_t((d_0)_+)\bigr)\dd t\qquad(T>0)
\end{equation}
for \(f(t)=\log(1+t)\), and for \(f(t)=\frac t{1+t}\) if \(\|d_0\|\le1\). On the real vector space of the self-adjoint \(z\in\mathcal N\) with \(uzu=-z\)
\begin{equation}\label{e:norm}
z\longmapsto\int_0^T\mu_t(z_+)\dd t=\frac12\int_0^{2T}\mu_t(z)\dd t
\end{equation}
is a norm, and \(|\mu_t(z_+)-\mu_t(z'_+)|\le\|z-z'\|\).

\subsection{A trace inequality}

\begin{lemma}\label{l:trace}
Let \(c\in\mathcal N\) be positive with \(ucu=c\), and let \(d=\ii[x,c]\). Let \(\nu\ge0\), and let \(p\in\mathcal N\) be a projection of finite trace with \(1_{(\nu,\infty)}(d)\le p\le1_{[\nu,\infty)}(d)\). Let \(k\) be a continuous nondecreasing function on \([0,\|d\|]\) with \(k(0)=0\), and let \(w=p\,k(d_+)\). Then
\[
2\,\tau(wc)\ge\tau(wd).
\]
\end{lemma}

\begin{proof}
The projection \(p\) commutes with \(d\), and \(w=k(pd_+)\) is positive with finite trace. We have \(\mu_t(w)=k(\mu_t(d_+))\) for \(t<\tau(p)\) and \(\mu_t(w)=0\) for \(t\ge\tau(p)\). Let \(v\in\mathcal N\) be unitary. The operators \(vd_+v^*\) and \(vd_-v^*\) have the same generalized singular values as \(d_+\). So by (iv) the numbers \(\tau(wvd_+v^*)\) and \(\tau(wvd_-v^*)\) lie between \(0\) and
\[
\kappa=\int_0^{\tau(p)}k\bigl(\mu_t(d_+)\bigr)\,\mu_t(d_+)\dd t=\tau(wd_+)=\tau(wd).
\]
Let \(F(t)=\tau(w\,\ee^{\ii tx}c\,\ee^{-\ii tx})\) for \(t\in\RR\). Then \(F\ge0\), and \(F'=g\) with \(g(t)=\tau(w\,\ee^{\ii tx}d\,\ee^{-\ii tx})\). This function extends to an entire function with \(|g(z)|\le\tau(w)\|d\|\ee^{2|\Img z|}\), and for real \(t\) we have \(|g(t)|\le\kappa=g(0)\). If \(\kappa=0\), there is nothing to prove. Otherwise Lemma~\ref{l:bs} with \(\alpha=0\) gives
\[
\tau(wc)=F(0)\ge\int_{-\pi/4}^0g(t)\dd t\ge\int_{-\pi/4}^0\kappa\cos2t\dd t=\tfrac12\kappa .\qedhere
\]
\end{proof}

\subsection{How the singular values change}

For \(s\ge0\) let
\[
a_s=a(1+sa)^{-1},\qquad d_s=\ii[x,a_s]=(1+sa)^{-1}d_0(1+sa)^{-1},\qquad m_s(t)=\mu_t((d_s)_+).
\]
The formula for \(d_s\) is \eqref{e:resolvent}. It shows that \(d_s\) is \(\tau\)-compact and that \(\|d_s\|\le\|d_0\|\). We fix \(T>0\). In this subsection \(O(h)\) and \(O(h^2)\) stand for numbers and operators whose absolute value or norm is at most \(h\) or \(h^2\) times a constant that depends only on \(\|a\|\) and~\(T\).

Let \(0<s\le1\) and \(0\le v\le1\). We write \(c=a_s\) and \(d=d_s\). If \(\tau(1_{(0,\infty)}(d))\le T\), let \(p\) be this projection, and let \(\nu=0\). Otherwise let \(\nu=\mu_T(d_+)\). Then \(\nu>0\) and \(\tau(1_{(\nu,\infty)}(d))\le T\le\tau(1_{[\nu,\infty)}(d))<\infty\). Since \(\mathcal N\) has no minimal projections, there is a projection \(p\) with \(\tau(p)=T\) between these two. In both cases
\begin{equation}\label{e:top}
\int_0^T\psi(m_s(t))\dd t=\tau\bigl(p\,\psi(d_+)\bigr)
\end{equation}
for every continuous nondecreasing function \(\psi\) on \([0,\infty)\) with \(\psi(0)=0\).

Let \(0<h\le s\). By \eqref{e:difference} \(a_{s-h}=a_s+ha_s^2+O(h^2)\), and \(\ii[x,c^2]=dc+cd\). So for \(B=pd=pd_+\) and \(B_h=pd_{s-h}p\) we have
\begin{equation}\label{e:compression}
B_h=B+h\,p(dc+cd)p+O(h^2).
\end{equation}
Let \(\psi\) be continuous and nondecreasing on an interval that contains the spectrum of \(B_h\) and \([0,\infty)\), with \(\psi(0)=0\). From \(B_h\le p(d_{s-h})_+p\) and (vi) we get \(\mu_t((B_h)_+)\le m_{s-h}(t)\), and hence
\begin{equation}\label{e:lower}
\int_0^T\psi(m_{s-h}(t))\dd t\ge\tau\bigl(\psi((B_h)_+)\bigr)\ge\tau\bigl(\psi(B_h)\bigr).
\end{equation}
Here and below functions of \(B\) and \(B_h\) are formed in the algebra \(p\mathcal Np\), whose trace is at most \(T\). We apply this to the functions
\[
\psi(\lambda)=\log(1+(v+h)\lambda)\qquad\text{and}\qquad\psi(\lambda)=\frac\lambda{1+(v+h)\lambda}
\]
with small \(h\), for which \(p+(v+h)B_h\ge\frac12p\). Let \(S=p+vB\), and let \(S^{-1}\) be the inverse of \(S\) in \(p\mathcal Np\). If a smooth function of an operator is integrated with a finite trace, its derivative is the trace of the derivative of the function times the derivative of the operator. By \eqref{e:compression} this gives
\begin{align}
\tau\bigl(\log(p+(v+h)B_h)\bigr)&=\tau(\log S)+h\,\tau\bigl(S^{-1}B+vS^{-1}(dc+cd)\bigr)+O(h^2),\label{e:firstlog}\\
\tau\bigl(B_h(p+(v+h)B_h)^{-1}\bigr)&=\tau(S^{-1}B)+h\,\tau\bigl(S^{-2}(dc+cd)-S^{-2}B^2\bigr)+O(h^2).\label{e:firstres}
\end{align}

\emph{The logarithm.} Let \(w=vS^{-1}B\). This is \(p\,k(d_+)\) with the nondecreasing function \(k(\lambda)=\frac{v\lambda}{1+v\lambda}\). Since \(S^{-1}\) and \(p\) commute with \(d\), Lemma~\ref{l:trace} gives
\[
v\,\tau\bigl(S^{-1}(dc+cd)\bigr)=2\,\tau(wc)\ge\tau(wd)=v\,\tau(S^{-1}B^2).
\]
So the coefficient of \(h\) in \eqref{e:firstlog} is at least \(\tau(S^{-1}(B+vB^2))=\tau(B)\). By \eqref{e:lower} and \eqref{e:top}
\begin{equation}\label{e:steplog}
\int_0^T\log\bigl(1+(v+h)m_{s-h}(t)\bigr)\dd t\ge\int_0^T\log\bigl(1+v\,m_s(t)\bigr)\dd t+h\int_0^Tm_s(t)\dd t+O(h^2).
\end{equation}

\emph{The function \(\frac\lambda{1+v\lambda}\).} Suppose that \(\|d_0\|\le1\). Let \(w=S^{-2}B=p\,k(d_+)\) with \(k(\lambda)=\frac\lambda{(1+v\lambda)^2}\). This function is nondecreasing on \([0,1]\), because \(v\le1\), and \([0,1]\) contains \([0,\|d\|]\). So \(\tau(S^{-2}(dc+cd))=2\,\tau(wc)\ge\tau(wd)=\tau(S^{-2}B^2)\) by Lemma~\ref{l:trace}, and the coefficient of \(h\) in \eqref{e:firstres} is not negative. Hence
\begin{equation}\label{e:stepres}
\int_0^T\frac{m_{s-h}(t)}{1+(v+h)m_{s-h}(t)}\dd t\ge\int_0^T\frac{m_s(t)}{1+v\,m_s(t)}\dd t+O(h^2).
\end{equation}

\subsection{End of the proof}

\begin{proof}[Proof of Theorem~\ref{t:sums}]
We prove \eqref{e:plus}. First let \(f(t)=\log(1+t)\). For \(0\le s\le1\) let
\[
L(s)=\int_0^s\!\int_0^Tm_\sigma(t)\dd t\dd\sigma+\int_0^T\log\bigl(1+(1-s)\,m_s(t)\bigr)\dd t .
\]
Since \(|m_\sigma(t)-m_s(t)|\le\|d_\sigma-d_s\|=O(h)\) for \(s-h\le\sigma\le s\), the first term decreases by \(h\int_0^Tm_s(t)\dd t+O(h^2)\) if \(s\) is replaced by \(s-h\). So \eqref{e:steplog} with \(v=1-s\) shows that \(L(s-h)\ge L(s)+O(h^2)\) for \(0<s\le1\) and all sufficiently small \(h\le s\). If we go from \(1\) to \(0\) in \(n\) steps of the length \(\frac1n\) and let \(n\to\infty\), we get \(L(0)\ge L(1)\). Here \(L(0)\) is the right side of \eqref{e:plus}. On the other hand \(\log(1+a)=\int_0^1a_s\dd s\), hence \(\ii[x,\log(1+a)]=\int_0^1d_s\dd s\), and since \eqref{e:norm} is a norm, the left side of \eqref{e:plus} is at most \(\int_0^1\int_0^Tm_s(t)\dd t\dd s=L(1)\).

Now let \(f(t)=\frac t{1+t}\) and \(\|d_0\|\le1\). By \eqref{e:stepres} with \(v=1-s\) the function
\[
K(s)=\int_0^T\frac{m_s(t)}{1+(1-s)\,m_s(t)}\dd t
\]
satisfies \(K(s-h)\ge K(s)+O(h^2)\), and as before \(K(0)\ge K(1)\). Since \(f(a)=a_1\), this is \eqref{e:plus}.
\end{proof}

For \(f(t)=\frac t{1+t}\) and \(\|d_0\|>1\) the weights \(\frac\lambda{(1+v\lambda)^2}\) decrease for large \(\lambda\) if \(v\) is near \(1\), and then Lemma~\ref{l:trace} cannot be applied. For the logarithm the weights are increasing for all \(v\), and so we need no condition on the commutator.

\begin{remark}\label{r:mixed}
The two functionals can be added. This gives \eqref{e:sums} without a condition on \(N\) also for
\[
f(t)=\log\Bigl(1+\frac tr\Bigr)+\frac{\kappa t}{r+t}\qquad(r>0,\ 0\le\kappa\le1),
\]
and hence for integrals of these functions with respect to \(r\), where \(\kappa\) may depend on~\(r\). To see this, let \(r=1\). Since \(0\le a_s\le\frac1s\) and \(\|x\|\le1\), we have \(\|d_s\|\le\frac1s\). We take \(\psi(\lambda)=\log(1+(v+h)\lambda)+\kappa\lambda(1+(v+h)\lambda)^{-1}\) in \eqref{e:lower} and add \eqref{e:firstlog} and \(\kappa\) times \eqref{e:firstres}. The weight is now
\(p\,k(d_+)\) with
\[
k(\lambda)=\frac{v\lambda}{1+v\lambda}+\frac{\kappa\lambda}{(1+v\lambda)^2},\qquad k'(\lambda)=\frac{v(1+v\lambda)+\kappa(1-v\lambda)}{(1+v\lambda)^3} .
\]
For \(v=1-s\) this function is nondecreasing on \([0,\frac1s]\), and this interval contains \([0,\|d_s\|]\): if \(\kappa>v\) and \(\lambda\le\frac1s\), then \((\kappa-v)v\lambda\le(\kappa-v)\frac vs\le\kappa+v\), because \(s(\kappa+v)-v(\kappa-v)=v+\kappa-2\kappa v\ge0\). So Lemma~\ref{l:trace} shows that the coefficient of \(h\) is again at least \(\tau(B)\), and as before \(L(0)+\kappa K(0)\ge L(1)+\kappa K(1)\). Since \eqref{e:norm} is a norm, the
right side is at least the left side of \eqref{e:plus} for \(f(t)=\log(1+t)+\frac{\kappa t}{1+t}\).
\end{remark}

\begin{proof}[Proof of Theorem~\ref{thm:D}]
We may assume that \(\|x\|=1\). Let \(\mathcal N\) be the crossed product of \(M\) with the modular automorphism group of a faithful normal semifinite weight on \(M\), and let \(\tau\) be its canonical trace. The elements of \(L^p(M)\) are \(\tau\)-measurable operators affiliated with \(\mathcal N\), and \(\mu_t(y)=t^{-1/p}\|y\|_p\) for \(y\in L^p(M)\) \cite[Lemma~4.8]{FK86}. Let first \(r<p\). The operator \(hx-xk\) is \(\tau\)-compact, and \(h^rx-xk^r\) belongs to \(L^{p/r}(M)\). Hence \eqref{e:sums} for \(f(t)=t^r\) and \(T=1\) says that
\[
\|h^rx-xk^r\|_{p/r}\int_0^1t^{-r/p}\dd t\le\|hx-xk\|_p^r\int_0^1t^{-r/p}\dd t .
\]
The integral is finite, because \(r<p\).

Now let \(p=r\). For \(q>r\) the operators \(h^{r/q}\) and \(k^{r/q}\) belong to \(L^q(M)\), and what we have proved says that
\[
\mu_1\bigl(h^{r^2/q}x-xk^{r^2/q}\bigr)\le\mu_1\bigl(h^{r/q}x-xk^{r/q}\bigr)^r,
\]
because \(\mu_1\) is the norm on each of the spaces \(L^q(M)\) and \(L^{q/r}(M)\). Let \(q\to r\). The functions \(t^{r^2/q}\) and \(t^{r/q}\) converge to \(t^r\) and \(t\) uniformly on bounded sets. So the two operators converge to \(h^rx-xk^r\) and \(hx-xk\) in the measure topology. The functions \(t\mapsto\mu_t\) of the limits are multiples of \(t^{-1}\) and \(t^{-1/r}\), and so they are continuous. Therefore the numbers \(\mu_1\) converge \cite[Lemma~3.4]{FK86}, and we get \(\|h^rx-xk^r\|_1\le\|hx-xk\|_r^r\).
\end{proof}

\section{Remarks and questions}\label{sec:open}

\subsection{The other conjecture of Herrera}

Conjecture~1.8 in \cite{Her23} says that \eqref{e:her0} holds for \(\|x\|\le1\), all operator monotone functions \(f\ge0\) and all unitarily invariant norms, for matrices and also for compact operators \(a,b\ge0\) with finite norm on a Hilbert space~\(H\). For the operator norm it is a case of Theorem~\ref{thm:A}. For the functions of Theorem~\ref{thm:C} and of Remark~\ref{r:mixed} it is true for matrices, and by Section~\ref{sec:sums} with \(\mathcal N=B(H)\) the inequality for the sums of the \(m\) largest singular values holds for compact operators too. In general it is open, for example for \(f(t)=\frac t{1+t}\) and \(\|ax-xb\|>1\). By L\"owner's formula and the triangle inequality for the sums of the \(m\) largest singular values this case, for all \(m\), would imply the conjecture for all~\(f\).

We looked for counterexamples with \(f(t)=\frac t{1+t}\). For matrices of the sizes
\(n=3,4,5,6\) and the sums of the \(m\) largest singular values, \(2\le m\le n\), we maximized the quotient of the two sides of \eqref{e:her0} numerically, each time from \(1250\) random starting points on several scales. Apart from rounding errors no quotient was larger than~\(1\). The program is the ancillary file \texttt{search\_conjecture\_1\_8.py}.

A proof needs more than Lemma~\ref{l:trace}. For matrices, and after the reductions of Section~\ref{sec:reductions}, the lemma says that the positive eigenvalues \(\lambda_1(s)\ge\lambda_2(s)\ge\cdots\) of \(\ii[x,a_s]\) satisfy \(\lambda_j'=-\gamma_j\lambda_j\) with \(\gamma_1+\dots+\gamma_m\ge\lambda_1+\dots+\lambda_m\) for all \(m\), where they are different. This alone does not give the inequality. For example, let
\[
\begin{aligned}
\lambda_1(s)&=(\ee^s-1)^{-1},&\lambda_2(s)&=1&&\text{for }0<s\le\log2,\\
\lambda_1(s)&=(1+s-\log2)^{-1},&\lambda_2(s)&=\lambda_1(s)&&\text{for }s\ge\log2.
\end{aligned}
\]
These functions satisfy the conditions, with \(\gamma_1=\lambda_1+\lambda_2\) and \(\gamma_2=0\) in the first interval, and \(\lambda_1(1)+\lambda_2(1)=1.530\ldots\). Since \(\lambda_1(s)\to\infty\) and \(\lambda_2(s)\to1\) for \(s\to0\), the inequality for \(\frac t{1+t}\) would give the bound \(\frac32\).

For powers and the Schatten norms of matrices Theorems~\ref{thm:A} and~\ref{thm:D} may have a common form. \emph{Let \(0<r<1\), \(1\le p,q\le\infty\) and \(\frac1s=\frac{1-r}q+\frac rp\). Is it true that
\[
\|a^rx-xb^r\|_s\le\|x\|_q^{1-r}\,\|ax-xb\|_p^r
\]
for all matrices \(x\) and all positive matrices \(a,b\)?} For \(q=p\) this is a case of Theorem~\ref{thm:A}, for \(q=\infty\) a case of Theorem~\ref{thm:D}, and for \(b=0\) it follows from the three lines theorem. In general we do not know the answer. In a numerical search from \(23040\) random starting points, with matrices of the sizes \(2\) to \(5\) and various \(r\), \(p\) and~\(q\), we found no counterexample. The program is the ancillary file \texttt{question\_powers.py}.

Conjectures 1.8 and~1.9 of \cite{Her23} are both about sums of singular values. For single singular values the inequality \(s_j(f(a)x-xf(b))\le f(s_j(ax-xb))\) does not hold in general.

\begin{example}\label{x:single}
Let \(f(t)=\frac t{t+14}\),
\[
a=\begin{pmatrix}5&6-4\ii&1-4\ii\\6+4\ii&12&6-4\ii\\1+4\ii&6+4\ii&5\end{pmatrix},\qquad x=\begin{pmatrix}1&0&0\\0&0&0\\0&0&-1\end{pmatrix}.
\]
Then \(a=vv^*+4ww^*\ge0\) with \(v=(1,2,1)^{\mathsf T}\) and \(w=(1,1+\ii,\ii)^{\mathsf T}\). The characteristic polynomial of \(\ii[x,a]\) is \(\lambda^3-172\lambda+128\), and its zeros are \(0.7466\ldots\), \(12.725\ldots\) and \(-13.472\ldots\). So the smallest singular value of \([a,x]\) is
\(0.7466\ldots\), and \(f(0.7466\ldots)=0.05062\ldots\), while the characteristic polynomial of \(\ii[x,f(a)]\) is \(\lambda^3-\frac{2243}{17424}\lambda+\frac7{1089}\), and the smallest singular value of \([f(a),x]\) is \(0.05096\ldots\). Hence \(s_3([f(a),x])>f(s_3([a,x]))\). Since \(14>\|[a,x]\|\), the function \(f\) is one of those of Theorem~\ref{thm:C}.
\end{example}

\subsection{Approximation of \texorpdfstring{\(f\)}{f}}

Herrera's proof writes \(f=g+(f-g)\), where \(g\) is a function for which the commutator \([g(a),x]\) can be estimated directly. For a real function \(g\) on \([0,\infty)\) let \(\|g\|_{\mathrm{CL}}\) be the smallest constant with \(\|[g(a),x]\|\le\|g\|_{\mathrm{CL}}\|[a,x]\|\) for all positive operators \(a\) and all bounded
operators \(x\) (it is \(\infty\) if there is none), and let \(\osc(h)=\sup h-\inf h\) on \([0,\infty)\). Since \(\|[h(a),x]\|\le\osc(h)\|x\|\),
\[
\|[f(a),x]\|\le\tilde E_f(\nu):=\inf_g\bigl(\osc(f-g)+\nu\,\|g\|_{\mathrm{CL}}\bigr)\qquad\text{if }\|x\|\le1,\ \|[a,x]\|=\nu .
\]
Conjecture~5.1 in \cite{Her23}, in the case of the operator norm, says that \(\tilde E_f(\nu)\le f(\nu)\) for all \(\nu>0\). This would give Theorem~\ref{thm:A} for \(a=b\). Conjecture~1.10 there is stronger: only the functions \(g\) are admitted for which \(g'\) is the Fourier transform of a finite positive measure, and
\(\|g\|_{\mathrm{CL}}\) is replaced by the number \(g'(0)\), which is at least as large. By the following proposition neither of them holds for any function \(f\) with \(f(0)=0\) that is not linear.

\begin{proposition}\label{p:approximation}
Let \(f\) be operator monotone on \([0,\infty)\) with \(f(0)=0\). If \(f\) is not linear, then \(\tilde E_f(\nu)>f(\nu)\) for every \(\nu>0\).
\end{proposition}

\begin{proof}
Suppose that \(\tilde E_f(\nu)\le f(\nu)\). We choose \(g_n\) with \(g_n(0)=0\) such that \(\osc(f-g_n)+\nu\|g_n\|_{\mathrm{CL}}\to\tilde E_f(\nu)\). The Lipschitz constant of \(g_n\) is at most \(\|g_n\|_{\mathrm{CL}}\), as one sees from \eqref{e:example} with \(\bigl(\begin{smallmatrix}t&0\\0&s\end{smallmatrix}\bigr)\) in place of~\(a\), and these numbers are bounded. So a subsequence converges uniformly on bounded
sets to a function \(g\), and \(\osc(f-g)+\nu\kappa\le\tilde E_f(\nu)\) with \(\kappa=\|g\|_{\mathrm{CL}}\). Hence
\[
f(\nu)\ge\osc(f-g)+\nu\kappa\ge(f-g)(\nu)-(f-g)(0)+\nu\kappa=f(\nu)+(\nu\kappa-g(\nu))\ge f(\nu).
\]
So we have equality everywhere: \(g(\nu)=\kappa\nu\), and since \(g\) has the Lipschitz constant \(\kappa\) at most, \(g(t)=\kappa t\) on \([0,\nu]\); and \(\osc(f-g)=f(\nu)-\kappa\nu\).

We show that \(g(t)=\kappa t\) for all \(t\ge0\). This is clear if \(\kappa=0\), and otherwise we may replace \(g\) by \(g/\kappa\) and assume that \(\kappa=1\). Let \(t>\nu\), and let \(t',r_1,r_2\) be three different points of \([0,\nu]\). For the matrices \(\bigl(\begin{smallmatrix}t&0\\0&t'\end{smallmatrix}\bigr)\) and \(\bigl(\begin{smallmatrix}r_1&0\\0&r_2\end{smallmatrix}\bigr)\) in place of \(a\) and \(b\) the
definition of \(\|g\|_{\mathrm{CL}}\), with Step~1 in the second proof of Theorem~\ref{thm:A}, says that the map
\[
\begin{pmatrix}y_{11}&y_{12}\\y_{21}&y_{22}\end{pmatrix}\longmapsto\begin{pmatrix}m_1y_{11}&m_2y_{12}\\y_{21}&y_{22}\end{pmatrix},\qquad m_j=\frac{g(t)-r_j}{t-r_j},
\]
does not increase the operator norm. Apply it to the unitary matrix \(\frac1{\sqrt2}\bigl(\begin{smallmatrix}1&-1\\1&1\end{smallmatrix}\bigr)\). If \(v\) is the image, then \(vv^*\le1\), the lower right entry of \(vv^*\) is \(1\), and the entry beside it is \(\frac12(m_1-m_2)\). So \(m_1=m_2\), and this means
\(g(t)=t\).

Now \(f(t)-\kappa t\) is a concave function on \([0,\infty)\) with the value \(0\) at \(0\), whose oscillation is its value at~\(\nu\). So its supremum is its value at \(\nu\), and its infimum is \(0\). A concave function that is bounded below on \([0,\infty)\) is nondecreasing. Hence \(f(t)-\kappa t\) is constant on \([\nu,\infty)\), and
since \(f\) is analytic on \((0,\infty)\) and \(f(0)=0\), it follows that \(f(t)=\kappa t\).
\end{proof}

So a proof that splits \([f(a),x]\) into \([g(a),x]\) and \([(f-g)(a),x]\) cannot give the factor \(1\). The two parts in the proof of Proposition~\ref{p:key} do not have this form. For the Hilbert--Schmidt norm the situation is different: there \(\|g\|_{\mathrm{CL}}\) is the Lipschitz constant of \(g\), and Herrera's argument gives the factor \(1\) \cite[Theorem~9.8]{Her23}.

\end{document}